\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=14pt,headsep=12pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172F42}
\definecolor{deep}{HTML}{00625D}
\definecolor{rust}{HTML}{9D4118}
\definecolor{soft}{HTML}{4C6372}
\definecolor{faint}{HTML}{D2DFDF}
\hypersetup{pdftitle={Two exact Zarankiewicz numbers for rectangle-free squares of orders 34 and 35},
 pdfauthor={Junwei Gan},pdfsubject={Extremal combinatorics and computer-assisted proofs},
 pdfkeywords={Zarankiewicz numbers, C4-free bipartite graphs, rectangle-free matrices, enumeration},
 colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,bookmarksnumbered=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\renewcommand{\arraystretch}{1.13}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\sffamily\small\color{soft}\textbf{Junwei Gan}\hfil
    Zarankiewicz numbers at orders 34 and 35}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\sffamily\footnotesize\color{soft}PROJECT FOOTPRINT\quad /
    \quad Combinatorics\hfil \textbf{\thepage}}%
  \let\@evenfoot\@oddfoot}
\def\ps@first{\ps@paper\def\@oddhead{}\let\@evenhead\@oddhead}
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.4ex \@plus -.5ex \@minus -.3ex}{.9ex \@plus .1ex}{\sffamily\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-1.6ex \@plus -.4ex \@minus -.2ex}{.5ex}{\sffamily\large\bfseries\color{deep}}}
\newcommand{\dotrow}[2]{\@for\jj:=#2\do{%
 \put(\number\numexpr\jj-1\relax,#1){\rule{.84\unitlength}{.84\unitlength}}}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{\color{deep}#1.}\enspace}
\newcommand{\smallcap}[2]{\par\begingroup\small\color{soft}%
  \textsf{\textbf{\color{deep}#1.}}\enspace #2\par\endgroup}
\newcommand{\topk}{\operatorname{top}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\tpose}{\mathsf{T}}
\newcommand{\compact}{\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}%
\setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}}
\newcommand{\hashFour}{%
1c1740b83d8a4e5cc23287c0b001c32beded0d3b36ffbac351d3963df89fec9a%
}
\newcommand{\matrixFour}{%
\dotrow{33}{8,18,22,24,30,31}%
\dotrow{32}{6,13,16,22,23,27}%
\dotrow{31}{4,8,14,21,27,29}%
\dotrow{30}{1,3,7,19,24,27}%
\dotrow{29}{11,14,22,25,26,32}%
\dotrow{28}{5,6,10,14,18,19}%
\dotrow{27}{3,6,12,29,31,34}%
\dotrow{26}{3,5,8,15,17,23}%
\dotrow{25}{3,9,10,20,26,30}%
\dotrow{24}{1,4,6,15,25,30}%
\dotrow{23}{1,2,17,18,26,34}%
\dotrow{22}{4,5,7,13,26,31}%
\dotrow{21}{6,7,8,11,28,33}%
\dotrow{20}{2,3,13,21,25,28}%
\dotrow{19}{2,4,10,11,23,24}%
\dotrow{18}{8,9,16,19,25,34}%
\dotrow{17}{15,16,24,26,28,29}%
\dotrow{16}{12,19,21,23,26,33}%
\dotrow{15}{1,8,10,12,13,32}%
\dotrow{14}{2,5,9,22,29,33}%
\dotrow{13}{1,5,11,16,20,21}%
\dotrow{12}{11,13,17,19,29,30}%
\dotrow{11}{4,12,17,20,22,28}%
\dotrow{10}{9,11,12,15,18,27}%
\dotrow{9}{10,17,25,27,31,33}%
\dotrow{8}{7,18,20,23,25,29}%
\dotrow{7}{3,4,16,18,32,33}%
\dotrow{6}{7,10,15,21,22,34}%
\dotrow{5}{6,9,17,21,24,32}%
\dotrow{4}{5,27,28,30,32,34}%
\dotrow{3}{2,15,19,20,31,32}%
\dotrow{2}{2,7,12,14,16,30}%
\dotrow{1}{13,14,20,24,33,34}%
\dotrow{0}{1,9,14,23,28,31}
}
\newcommand{\hashFive}{%
9c1b918aa438cb16084b63ef3406cb45e36b0a297154c8efeeacbe867a06ad4e%
}
\newcommand{\matrixFive}{%
\dotrow{34}{2,6,11,14,26,31}%
\dotrow{33}{1,6,13,15,35}%
\dotrow{32}{5,6,17,22,24,28}%
\dotrow{31}{6,8,12,18,27,32}%
\dotrow{30}{6,16,19,25,29,33}%
\dotrow{29}{3,4,6,21,30,34}%
\dotrow{28}{2,4,5,13,27,29}%
\dotrow{27}{2,18,22,25,30,35}%
\dotrow{26}{1,2,9,12,16,24,34}%
\dotrow{25}{2,3,8,15,28,33}%
\dotrow{24}{2,17,19,21,23,32}%
\dotrow{23}{20,31,32,33,34,35}%
\dotrow{22}{9,15,21,22,29,31}%
\dotrow{21}{3,13,18,23,24,31}%
\dotrow{20}{1,4,8,10,17,25,31}%
\dotrow{19}{1,3,19,20,22,26,27}%
\dotrow{18}{10,18,26,28,29,34}%
\dotrow{17}{3,7,12,17,29,35}%
\dotrow{16}{14,15,16,17,18,20}%
\dotrow{15}{4,12,14,22,23,33}%
\dotrow{14}{3,5,9,14,25,32}%
\dotrow{13}{7,8,13,14,19,34}%
\dotrow{12}{10,14,21,24,27,35}%
\dotrow{11}{6,7,9,10,20,23}%
\dotrow{10}{7,16,27,28,30,31}%
\dotrow{9}{12,13,20,21,25,28}%
\dotrow{8}{5,8,16,23,26,35}%
\dotrow{7}{4,7,15,24,26,32}%
\dotrow{6}{9,13,17,26,30,33}%
\dotrow{5}{5,10,12,15,19,30}%
\dotrow{4}{4,9,11,19,28,35}%
\dotrow{3}{8,11,20,24,29,30}%
\dotrow{2}{11,15,23,25,27,34}%
\dotrow{1}{10,11,13,16,22,32}%
\dotrow{0}{1,5,7,11,18,21,33}
}
\newcommand{\supportrows}{%
1 & $\phantom{0}8\hspace{.63em}18\hspace{.63em}22\hspace{.63em}24\hspace{.63em}30\hspace{.63em}31$ & $\phantom{0}2\hspace{.63em}\phantom{0}6\hspace{.63em}11\hspace{.63em}14\hspace{.63em}26\hspace{.63em}31$ \\
2 & $\phantom{0}6\hspace{.63em}13\hspace{.63em}16\hspace{.63em}22\hspace{.63em}23\hspace{.63em}27$ & $\phantom{0}1\hspace{.63em}\phantom{0}6\hspace{.63em}13\hspace{.63em}15\hspace{.63em}35$ \\
3 & $\phantom{0}4\hspace{.63em}\phantom{0}8\hspace{.63em}14\hspace{.63em}21\hspace{.63em}27\hspace{.63em}29$ & $\phantom{0}5\hspace{.63em}\phantom{0}6\hspace{.63em}17\hspace{.63em}22\hspace{.63em}24\hspace{.63em}28$ \\
4 & $\phantom{0}1\hspace{.63em}\phantom{0}3\hspace{.63em}\phantom{0}7\hspace{.63em}19\hspace{.63em}24\hspace{.63em}27$ & $\phantom{0}6\hspace{.63em}\phantom{0}8\hspace{.63em}12\hspace{.63em}18\hspace{.63em}27\hspace{.63em}32$ \\
5 & $11\hspace{.63em}14\hspace{.63em}22\hspace{.63em}25\hspace{.63em}26\hspace{.63em}32$ & $\phantom{0}6\hspace{.63em}16\hspace{.63em}19\hspace{.63em}25\hspace{.63em}29\hspace{.63em}33$ \\
6 & $\phantom{0}5\hspace{.63em}\phantom{0}6\hspace{.63em}10\hspace{.63em}14\hspace{.63em}18\hspace{.63em}19$ & $\phantom{0}3\hspace{.63em}\phantom{0}4\hspace{.63em}\phantom{0}6\hspace{.63em}21\hspace{.63em}30\hspace{.63em}34$ \\
7 & $\phantom{0}3\hspace{.63em}\phantom{0}6\hspace{.63em}12\hspace{.63em}29\hspace{.63em}31\hspace{.63em}34$ & $\phantom{0}2\hspace{.63em}\phantom{0}4\hspace{.63em}\phantom{0}5\hspace{.63em}13\hspace{.63em}27\hspace{.63em}29$ \\
8 & $\phantom{0}3\hspace{.63em}\phantom{0}5\hspace{.63em}\phantom{0}8\hspace{.63em}15\hspace{.63em}17\hspace{.63em}23$ & $\phantom{0}2\hspace{.63em}18\hspace{.63em}22\hspace{.63em}25\hspace{.63em}30\hspace{.63em}35$ \\
9 & $\phantom{0}3\hspace{.63em}\phantom{0}9\hspace{.63em}10\hspace{.63em}20\hspace{.63em}26\hspace{.63em}30$ & $\phantom{0}1\hspace{.63em}\phantom{0}2\hspace{.63em}\phantom{0}9\hspace{.63em}12\hspace{.63em}16\hspace{.63em}24\hspace{.63em}34$ \\
10 & $\phantom{0}1\hspace{.63em}\phantom{0}4\hspace{.63em}\phantom{0}6\hspace{.63em}15\hspace{.63em}25\hspace{.63em}30$ & $\phantom{0}2\hspace{.63em}\phantom{0}3\hspace{.63em}\phantom{0}8\hspace{.63em}15\hspace{.63em}28\hspace{.63em}33$ \\
11 & $\phantom{0}1\hspace{.63em}\phantom{0}2\hspace{.63em}17\hspace{.63em}18\hspace{.63em}26\hspace{.63em}34$ & $\phantom{0}2\hspace{.63em}17\hspace{.63em}19\hspace{.63em}21\hspace{.63em}23\hspace{.63em}32$ \\
12 & $\phantom{0}4\hspace{.63em}\phantom{0}5\hspace{.63em}\phantom{0}7\hspace{.63em}13\hspace{.63em}26\hspace{.63em}31$ & $20\hspace{.63em}31\hspace{.63em}32\hspace{.63em}33\hspace{.63em}34\hspace{.63em}35$ \\
13 & $\phantom{0}6\hspace{.63em}\phantom{0}7\hspace{.63em}\phantom{0}8\hspace{.63em}11\hspace{.63em}28\hspace{.63em}33$ & $\phantom{0}9\hspace{.63em}15\hspace{.63em}21\hspace{.63em}22\hspace{.63em}29\hspace{.63em}31$ \\
14 & $\phantom{0}2\hspace{.63em}\phantom{0}3\hspace{.63em}13\hspace{.63em}21\hspace{.63em}25\hspace{.63em}28$ & $\phantom{0}3\hspace{.63em}13\hspace{.63em}18\hspace{.63em}23\hspace{.63em}24\hspace{.63em}31$ \\
15 & $\phantom{0}2\hspace{.63em}\phantom{0}4\hspace{.63em}10\hspace{.63em}11\hspace{.63em}23\hspace{.63em}24$ & $\phantom{0}1\hspace{.63em}\phantom{0}4\hspace{.63em}\phantom{0}8\hspace{.63em}10\hspace{.63em}17\hspace{.63em}25\hspace{.63em}31$ \\
16 & $\phantom{0}8\hspace{.63em}\phantom{0}9\hspace{.63em}16\hspace{.63em}19\hspace{.63em}25\hspace{.63em}34$ & $\phantom{0}1\hspace{.63em}\phantom{0}3\hspace{.63em}19\hspace{.63em}20\hspace{.63em}22\hspace{.63em}26\hspace{.63em}27$ \\
17 & $15\hspace{.63em}16\hspace{.63em}24\hspace{.63em}26\hspace{.63em}28\hspace{.63em}29$ & $10\hspace{.63em}18\hspace{.63em}26\hspace{.63em}28\hspace{.63em}29\hspace{.63em}34$ \\
18 & $12\hspace{.63em}19\hspace{.63em}21\hspace{.63em}23\hspace{.63em}26\hspace{.63em}33$ & $\phantom{0}3\hspace{.63em}\phantom{0}7\hspace{.63em}12\hspace{.63em}17\hspace{.63em}29\hspace{.63em}35$ \\
19 & $\phantom{0}1\hspace{.63em}\phantom{0}8\hspace{.63em}10\hspace{.63em}12\hspace{.63em}13\hspace{.63em}32$ & $14\hspace{.63em}15\hspace{.63em}16\hspace{.63em}17\hspace{.63em}18\hspace{.63em}20$ \\
20 & $\phantom{0}2\hspace{.63em}\phantom{0}5\hspace{.63em}\phantom{0}9\hspace{.63em}22\hspace{.63em}29\hspace{.63em}33$ & $\phantom{0}4\hspace{.63em}12\hspace{.63em}14\hspace{.63em}22\hspace{.63em}23\hspace{.63em}33$ \\
21 & $\phantom{0}1\hspace{.63em}\phantom{0}5\hspace{.63em}11\hspace{.63em}16\hspace{.63em}20\hspace{.63em}21$ & $\phantom{0}3\hspace{.63em}\phantom{0}5\hspace{.63em}\phantom{0}9\hspace{.63em}14\hspace{.63em}25\hspace{.63em}32$ \\
22 & $11\hspace{.63em}13\hspace{.63em}17\hspace{.63em}19\hspace{.63em}29\hspace{.63em}30$ & $\phantom{0}7\hspace{.63em}\phantom{0}8\hspace{.63em}13\hspace{.63em}14\hspace{.63em}19\hspace{.63em}34$ \\
23 & $\phantom{0}4\hspace{.63em}12\hspace{.63em}17\hspace{.63em}20\hspace{.63em}22\hspace{.63em}28$ & $10\hspace{.63em}14\hspace{.63em}21\hspace{.63em}24\hspace{.63em}27\hspace{.63em}35$ \\
24 & $\phantom{0}9\hspace{.63em}11\hspace{.63em}12\hspace{.63em}15\hspace{.63em}18\hspace{.63em}27$ & $\phantom{0}6\hspace{.63em}\phantom{0}7\hspace{.63em}\phantom{0}9\hspace{.63em}10\hspace{.63em}20\hspace{.63em}23$ \\
25 & $10\hspace{.63em}17\hspace{.63em}25\hspace{.63em}27\hspace{.63em}31\hspace{.63em}33$ & $\phantom{0}7\hspace{.63em}16\hspace{.63em}27\hspace{.63em}28\hspace{.63em}30\hspace{.63em}31$ \\
26 & $\phantom{0}7\hspace{.63em}18\hspace{.63em}20\hspace{.63em}23\hspace{.63em}25\hspace{.63em}29$ & $12\hspace{.63em}13\hspace{.63em}20\hspace{.63em}21\hspace{.63em}25\hspace{.63em}28$ \\
27 & $\phantom{0}3\hspace{.63em}\phantom{0}4\hspace{.63em}16\hspace{.63em}18\hspace{.63em}32\hspace{.63em}33$ & $\phantom{0}5\hspace{.63em}\phantom{0}8\hspace{.63em}16\hspace{.63em}23\hspace{.63em}26\hspace{.63em}35$ \\
28 & $\phantom{0}7\hspace{.63em}10\hspace{.63em}15\hspace{.63em}21\hspace{.63em}22\hspace{.63em}34$ & $\phantom{0}4\hspace{.63em}\phantom{0}7\hspace{.63em}15\hspace{.63em}24\hspace{.63em}26\hspace{.63em}32$ \\
29 & $\phantom{0}6\hspace{.63em}\phantom{0}9\hspace{.63em}17\hspace{.63em}21\hspace{.63em}24\hspace{.63em}32$ & $\phantom{0}9\hspace{.63em}13\hspace{.63em}17\hspace{.63em}26\hspace{.63em}30\hspace{.63em}33$ \\
30 & $\phantom{0}5\hspace{.63em}27\hspace{.63em}28\hspace{.63em}30\hspace{.63em}32\hspace{.63em}34$ & $\phantom{0}5\hspace{.63em}10\hspace{.63em}12\hspace{.63em}15\hspace{.63em}19\hspace{.63em}30$ \\
31 & $\phantom{0}2\hspace{.63em}15\hspace{.63em}19\hspace{.63em}20\hspace{.63em}31\hspace{.63em}32$ & $\phantom{0}4\hspace{.63em}\phantom{0}9\hspace{.63em}11\hspace{.63em}19\hspace{.63em}28\hspace{.63em}35$ \\
32 & $\phantom{0}2\hspace{.63em}\phantom{0}7\hspace{.63em}12\hspace{.63em}14\hspace{.63em}16\hspace{.63em}30$ & $\phantom{0}8\hspace{.63em}11\hspace{.63em}20\hspace{.63em}24\hspace{.63em}29\hspace{.63em}30$ \\
33 & $13\hspace{.63em}14\hspace{.63em}20\hspace{.63em}24\hspace{.63em}33\hspace{.63em}34$ & $11\hspace{.63em}15\hspace{.63em}23\hspace{.63em}25\hspace{.63em}27\hspace{.63em}34$ \\
34 & $\phantom{0}1\hspace{.63em}\phantom{0}9\hspace{.63em}14\hspace{.63em}23\hspace{.63em}28\hspace{.63em}31$ & $10\hspace{.63em}11\hspace{.63em}13\hspace{.63em}16\hspace{.63em}22\hspace{.63em}32$ \\
35 & \textemdash & $\phantom{0}1\hspace{.63em}\phantom{0}5\hspace{.63em}\phantom{0}7\hspace{.63em}11\hspace{.63em}18\hspace{.63em}21\hspace{.63em}33$ \\%
}
\newcommand{\permutationrows}{%
34 & 0 & $15\hspace{.63em}26\hspace{.63em}20\hspace{.63em}10\hspace{.63em}16\hspace{.63em}\phantom{0}1\hspace{.63em}17\hspace{.63em}31\hspace{.63em}27\hspace{.63em}18\hspace{.63em}\phantom{0}6\hspace{.63em}23\hspace{.63em}\phantom{0}2\hspace{.63em}33\hspace{.63em}\phantom{0}7\hspace{.63em}32\hspace{.63em}22\hspace{.63em}13$ \\
 &  & $19\hspace{.63em}28\hspace{.63em}14\hspace{.63em}12\hspace{.63em}29\hspace{.63em}30\hspace{.63em}\phantom{0}3\hspace{.63em}\phantom{0}4\hspace{.63em}25\hspace{.63em}24\hspace{.63em}34\hspace{.63em}\phantom{0}9\hspace{.63em}\phantom{0}8\hspace{.63em}11\hspace{.63em}21\hspace{.63em}\phantom{0}5$ \\
\addlinespace[2pt]
34 & 8 & $32\hspace{.63em}26\hspace{.63em}20\hspace{.63em}\phantom{0}3\hspace{.63em}22\hspace{.63em}17\hspace{.63em}\phantom{0}1\hspace{.63em}19\hspace{.63em}27\hspace{.63em}34\hspace{.63em}\phantom{0}6\hspace{.63em}13\hspace{.63em}\phantom{0}2\hspace{.63em}\phantom{0}7\hspace{.63em}33\hspace{.63em}15\hspace{.63em}16\hspace{.63em}23$ \\
 &  & $31\hspace{.63em}11\hspace{.63em}29\hspace{.63em}\phantom{0}5\hspace{.63em}14\hspace{.63em}\phantom{0}9\hspace{.63em}10\hspace{.63em}21\hspace{.63em}24\hspace{.63em}25\hspace{.63em}18\hspace{.63em}30\hspace{.63em}\phantom{0}8\hspace{.63em}28\hspace{.63em}\phantom{0}4\hspace{.63em}12$ \\
\addlinespace[2pt]
35 & 1 & $34\hspace{.63em}\phantom{0}1\hspace{.63em}12\hspace{.63em}24\hspace{.63em}\phantom{0}9\hspace{.63em}\phantom{0}2\hspace{.63em}\phantom{0}3\hspace{.63em}21\hspace{.63em}\phantom{0}6\hspace{.63em}\phantom{0}4\hspace{.63em}30\hspace{.63em}11\hspace{.63em}25\hspace{.63em}27\hspace{.63em}15\hspace{.63em}13\hspace{.63em}14\hspace{.63em}\phantom{0}5$ \\
 &  & $10\hspace{.63em}28\hspace{.63em}29\hspace{.63em}26\hspace{.63em}18\hspace{.63em}16\hspace{.63em}23\hspace{.63em}22\hspace{.63em}\phantom{0}7\hspace{.63em}\phantom{0}8\hspace{.63em}19\hspace{.63em}17\hspace{.63em}33\hspace{.63em}32\hspace{.63em}31\hspace{.63em}20\hspace{.63em}35$ \\
\addlinespace[2pt]
35 & 9 & $\phantom{0}2\hspace{.63em}\phantom{0}1\hspace{.63em}16\hspace{.63em}\phantom{0}9\hspace{.63em}24\hspace{.63em}34\hspace{.63em}11\hspace{.63em}26\hspace{.63em}\phantom{0}6\hspace{.63em}31\hspace{.63em}14\hspace{.63em}\phantom{0}3\hspace{.63em}\phantom{0}8\hspace{.63em}33\hspace{.63em}15\hspace{.63em}35\hspace{.63em}30\hspace{.63em}20$ \\
 &  & $17\hspace{.63em}23\hspace{.63em}32\hspace{.63em}21\hspace{.63em}19\hspace{.63em}12\hspace{.63em}28\hspace{.63em}\phantom{0}7\hspace{.63em}22\hspace{.63em}25\hspace{.63em}18\hspace{.63em}10\hspace{.63em}27\hspace{.63em}29\hspace{.63em}\phantom{0}4\hspace{.63em}\phantom{0}5\hspace{.63em}13$ \\%
}
\newcommand{\profilerows}{%
35 & 6 & 0 & $0^{6}$ & $1^{18},\, 2^{9}$ & $(5,3)^{2}$ \\
35 & 9 & 6 & $0^{3},\, 1^{6}$ & $2^{21}$ & $(5,3)^{5}$ \\
34 & 5 & 0 & $0^{5}$ & $0^{2},\, 1^{21},\, 2^{2}$ & $(5,2)^{2},\, (5,3)^{2}$ \\
34 & 6 & 3 & $0^{3},\, 1^{3}$ & $1^{21},\, 2^{3}$ & $(4,3),\, (5,3)^{3}$ \\
34 & 3 & 0 & $0^{3}$ & $0^{12},\, 1^{18}$ & $(4,3)$ \\%
}
\newcommand{\censusrows}{%
$3+3+3+3$ & 864 & 144 & 4752 & 432 & 0 \\
$3+3+6$ & 216 & 24 & 0 & 0 & 0 \\
$3+4+5$ & 0 & 0 & 0 & 0 & 0 \\
$3+9$ & 258 & 15 & 12 & 6 & 6 \\
$4+4+4$ & 512 & 64 & 256 & 128 & 256 \\
$4+8$ & 320 & 24 & 48 & 16 & 0 \\
$5+7$ & 0 & 0 & 0 & 0 & 0 \\
$6+6$ & 288 & 24 & 72 & 48 & 0 \\
$12$ & 104 & 5 & 4 & 2 & 2 \\
\midrule Total & 2562 & 300 & 5144 & 632 & 264 \\%
}
\newcommand{\cliquetable}{%
0 & $\{0,5\}$ & $\{10,13,17\}$ \\
1 & $\{0,8\}$ & $\{11,14,16\}$ \\
9 & $\{3,5\}$ & $\{4,7,14\}$ \\
10 & $\{3,10\}$ & $\{5,11,13\}$ \\%
}
\newcommand{\datadigest}{%
df990d47ab4101f3b3d3e655132e3ab62e6ca39deba0c7d8d9af4177c61d115c%
}

\begin{document}
\compact
\thispagestyle{first}
\begin{center}
{\sffamily\bfseries\color{ink}\fontsize{19.8}{23.5}\selectfont
Two exact Zarankiewicz numbers for\\
rectangle-free squares of orders 34 and 35\par}
\vspace{7pt}
{\large Junwei Gan\par}
{\small\color{soft}29 December 2026\par}
\end{center}
\begin{quotation}\noindent\small
\textbf{Abstract.}
Let $z(n)$ be the maximum weight of an $n\times n$ binary matrix in which
no two distinct rows have ones in two common columns.
We give a computer-assisted proof that $z(34)=204$ and $z(35)=213$.
An identity counting pairs of rows that fail to meet leaves two degree
profiles at order 35 and three at order 34. Four profiles lead to short
counting contradictions. In the fifth, the incidence matrix on twelve
rows and twelve columns intertwines two $2$-regular graphs.
A cycle recurrence gives $5\,144$ possible cores. Perfect matchings
give 264 candidate extensions, each with a four-clique in a graph that
would have to be three-colourable. At both orders a column permutation
of a known construction gives a symmetric maximizer.
\end{quotation}
\section{The two extremal values}\label{sec:intro}
The weight $\wt(M)$ is the number of ones in $M$. A rectangle consists of
four ones on two rows and two columns, with no adjacency requirement.
Thus $z(n)=z(n,n;2,2)$ is also the largest number of edges in a $C_4$-free
bipartite graph with both parts of size $n$. We use the maximum convention
of \cite{lib,oeis}.
\begin{theorem}\label{th:main}
Every rectangle-free binary square of order $34$ has weight at most $204$,
and every such square of order $35$ has weight at most $213$.
Consequently $z(34)=204$ and $z(35)=213$.
\end{theorem}
The lower bounds come from constructions by \texttt{pinetail-a}
\cite{lower}. On 29 December 2026 the intervals listed in \emph{Leaps in Bounds}
were $[204,211]$ and $[213,221]$ \cite{lib}. Our contribution concerns the
upper bounds. Deleting ones preserves rectangle-freeness, so it suffices
to exclude weights $205$ and $214$, respectively.
\begin{center}
\setlength{\unitlength}{3.70pt}
\begin{tabular}{@{}c@{\hspace{52pt}}c@{}}
\color{deep}\begin{picture}(34,35)\matrixFour\end{picture}&
\color{ink}\begin{picture}(35,35)\matrixFive\end{picture}\\[-1pt]
\small $n=34,\ \wt=204$ & \small $n=35,\ \wt=213$
\end{tabular}
\end{center}
\smallcap{Figure 1}{The public lower witnesses, with one filled cell per one.
The row supports in Appendix~\ref{app:support} give $510$ and $544$ distinct
unordered pairs of columns within rows. No pair occurs twice.}
A first count gives $\sum_j\binom{\deg j}2\le\binom n2$. Since
$\binom d2\ge6d-21$ for integral $d$, it yields upper bounds 212 and 221.
To distinguish arrays of similar weight, we also count which pairs cannot
meet. This gives separate arguments for the two orders. In particular,
the proof at order 35 does not assume the result at order 34.

\newpage
\section{Counting missed meetings}\label{sec:budget}
Two rows \emph{meet} if a column contains a one on each. In a rectangle-free
matrix they meet at most once. J.~Davies used high-degree vertices
to bound meetings near projective-plane orders \cite{jd} and obtained
$z(36)\le223$ in a separate supplement \cite{six}. We use his threshold
of seven and keep track of where the missing pairs occur. Constraints
on pair counts also play a role in the linear programming approach of
S.~Davies, Gill and Horsley \cite{dgh}.

A vertex is a row or a column. It is \emph{heavy} at degree at least seven,
\emph{ordinary} at six, and \emph{deficient} below six. Ordinary and deficient
vertices are \emph{light}. Fix one of the two pairs $(n,m)=(34,205),(35,214)$
and suppose a rectangle-free matrix of weight $m$ exists. Put
\[
   \Delta=m-6n,\qquad p=36-n.
\]
Let $h,k$ count heavy rows and columns, of total degrees $7h+a$ and $7k+b$,
and let $e$ count the ones at their intersections. Both $h$ and $k$ are
positive since $\Delta>0$. Write $x_j$ for the number of heavy neighbours
of column $j$, its \emph{load}. For a light column let $d_j=6-\deg j$. Define
\[
  D=\sum_{j\ {\rm light}}d_j=k+b-\Delta,\quad
  W=\sum_{j\ {\rm light}}d_jx_j,\quad \rho=ph+5a+e.
\]
The formula for $D$ follows by adding all column degrees. All statements
below also apply to the transpose, with $(h,a)$ exchanged with $(k,b)$.

\begin{lemma}[Deficiency identity]\label{lem:miss}
For a heavy row $i$ write $a_i=\deg i-7$, let $u_i$ count its heavy neighbours
and let $s_i$ be the sum of their excesses over seven. Let $w_i$ be the sum
of the deficiencies of its light neighbours and $\mu_i$ the number of other
rows that it misses. Then
\begin{equation}\label{eq:row}
 w_i=p+5a_i+u_i+s_i+\mu_i .
\end{equation}
If $P$ counts unordered missed heavy row pairs and $\ell$ counts missed
heavy--light row pairs, then
\begin{equation}\label{eq:miss}
 P=\binom h2-\sum_j\binom{x_j}2,\qquad
 W-\rho=\sum_{i\ {\rm heavy}}s_i+2P+\ell .
\end{equation}
\end{lemma}
\begin{proof}
The other rows reached through distinct neighbours of $i$ are disjoint.
A light neighbour contributes $5-d_j$, and a heavy one contributes six
plus its excess. Hence
\[
 n-1-\mu_i=\sum_{j\sim i}(\deg j-1)=5(7+a_i)+u_i+s_i-w_i ,
\]
which gives \eqref{eq:row}. Each column accounts for $\binom{x_j}2$ distinct
heavy row pairs, disjoint from those of every other column. Summing
\eqref{eq:row} counts each missed heavy pair twice and each mixed pair once.
\end{proof}

Since $d_j>0$ implies $x_j\le5$, the necessary conditions include
\begin{equation}\label{eq:budget}
 \rho\le W\le5D,\qquad P\ge0,\qquad L:=W-\rho-2P\ge\ell\ge0.
\end{equation}
In particular, $W=\rho$ forces $s_i=\mu_i=0$ for \emph{every} heavy row.
When also $a=0$, each such row receives exactly $p+u_i$ units of deficiency.

\newpage
\section{A finite list of signatures}\label{sec:sieve}
For $r>0$ let $q=\lfloor t/r\rfloor$ and
$B(t,r)=r\binom q2+q(t\bmod r)$. This is the minimum number of pairs
in the same box when distributing $t$ items among $r$ boxes. Moving one
item from a larger to a smaller box decreases the pair count whenever
their occupancies differ by at least two. Set $B(0,0)=0$ and $B(t,0)=+\infty$
for $t>0$.

\head{Step 1. Parameters}
Loop over $1\le h\le\lfloor m/7\rfloor$ and
$\max(0,\Delta-h)\le a\le m-7h$, and over the same ranges for $k,b$.
The lower limits express nonnegative total deficiency. Transpose once to
impose $(h,a)\ge(k,b)$ lexicographically. For each tuple try every integer
$0\le e\le\min(hk,7h+a,7k+b)$. Perform the following tests in both orientations.
With $y=7h+a-e$ and $Q=\binom h2-B(e,k)$ require
\begin{equation}\label{eq:coarse}
 \rho\le5D,\qquad B(7h+a,n)\le\binom h2,\qquad B(y,n-k)\le Q.
\end{equation}
The pair bound follows first on all columns, then separately on the heavy
and light columns. Indeed the heavy columns already use at least $B(e,k)$ pairs.

Following the use of nonnegative remainders in \cite{six}, put
$T_j(x)=(x-j)(x-j-1)/2$. The following supporting inequalities
$cdx\le Ad+F T_j(x)$ hold on all 28 integer points $d,x\ge0$, $d+x\le6$.
The four coefficient tuples $(j,c,A,F)$ are
\[
 (0,2,5,1),\quad(1,7,19,6),\quad(1,9,33,2),\quad(2,1,3,2).
\]
They can be checked by substituting $d=0,\ldots,6$ and $x=0,\ldots,6-d$.
Sum each over light columns. Using $W\ge\rho$, $\sum x_j=y$ on these columns
and $T_j(x)=\binom x2-jx+\binom{j+1}2$ gives the additional test
\begin{equation}\label{eq:support}
 c\rho\le AD+F\left(Q-jy+(n-k)\binom{j+1}2\right).
\end{equation}

\head{Step 2. Each side separately}
A column signature consists of the multiset of heavy loads and the multiset
of light $(\deg,x)$ entries. Generate each exactly once as follows.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Split $e$ into $k$ nonnegative loads at most $\min(h,7+b)$.
Any single heavy column has excess at most $b$.
\item Partition $D$ into at most $n-k$ positive parts $d\le6$. For each
part choose a load between $0$ and $\min(h,6-d)$. This includes zero columns.
\item Fill the remaining column positions with ordinary loads between
$0$ and $\min(h,6)$ so that all loads total $7h+a$. Retain \eqref{eq:budget}
with $L\ge0$ in place of the unknown mixed count.
\end{enumerate}
Within a fixed class and degree, sorting forgets only labels. A multiset
of $r$ loads summing to $t$ is produced in nonincreasing order by trying
the first load from $\lceil t/r\rceil$ to the smaller of the cap and $t$,
then recurring with this first load as the new cap. An empty list requires
$t=0$. The function $B$ bounds the cost of any unfilled positions.
Indeed a list of remaining sum $t$ on $r$ slots contributes at least
$B(t,r)$ more pairs. If this already exceeds the unused pair budget, the
prefix cannot extend. This pruning works even with additional load caps
because ignoring the caps can only decrease the minimum.

\newpage
\subsection{Pruning and pairing the two sides}
Two further tests reduce Step 2. If $D-d<p$, every heavy row must touch
the column of deficiency $d$, by \eqref{eq:row}. If all positive deficiencies
are one, there are $D$ deficient columns. Heavy row $i$ needs at least
$p+u_i$ of them. No two rows can use the same pair of columns, whence
\[
 \binom D2\ \ge\ \sum_{i\ {\rm heavy}}\binom{p+u_i}2
 \ \ge\ h\binom p2+pe .
\]
The last inequality drops the nonnegative terms $\binom{u_i}2$.

\head{Step 3. Misses on light rows}
For a list $V$ of nonnegative loads, let $\topk_j(V)$ be the sum of its
$j$ largest entries, using all entries if $j>|V|$. For a light row of
degree $r$ and load $u$, its meetings with heavy rows are bounded by
\[
   T(r,u)=\topk_u(V_{\rm heavy})+\topk_{r-u}(V_{\rm light}),
\]
where the two lists contain the column loads. Indeed its $u$ heavy
neighbours and $r-u$ light neighbours contribute at most these sums.
A demand exceeding a list size is already impossible. Require in both
directions
\begin{equation}\label{eq:mixed}
    \sum_{i\ {\rm light}}\max\{0,h-T(\deg i,u_i)\}\le L.
\end{equation}
Here $u_i$ denotes the load of row $i$ also for light rows. The left
side is a lower bound on $\ell$. In particular, taking the largest
neighbours afresh for different rows is safe.

\head{Enumeration conventions}
For each retained $(h,k,a,b,e)$, pair the two lists by a Cartesian
product. We retain both orders of distinct signatures when the two
parameter pairs agree. Loads are attached to their degrees throughout.
No ordering of the rows constrains the ordering of the columns.

\begingroup\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
\textbf{for} each parameter tuple in Step 1 satisfying \eqref{eq:coarse} and \eqref{eq:support} on both sides\\
\> $C\gets$ all signatures of Step 2 with parameters $(h,k,a,b,e)$\\
\> $U\gets$ all signatures of Step 2 with parameters $(k,h,b,a,e)$\\
\> \textbf{for} each $(c,r)\in C\times U$\\
\>\> \textbf{if} \eqref{eq:mixed} holds for $(c,r)$ and $(r,c)$, record the tuple and both signatures
\end{tabbing}
\endgroup
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$n$ & $m$ & Step 1 & Signature pairs & After Step 3 & After Step 4\\\midrule
34&205&60&3957&115&3\\
35&214&31&1431&2&\textemdash\\\bottomrule
\end{tabular}
\end{center}
\smallcap{Table 1}{Step 1 counts parameter tuples. The next columns count pairs
of signatures. Step 4 is used only at order 34.}

All ranges include their endpoints. The loops above are implemented in
\texttt{sieve.py}. A heavy vertex of very large degree is covered by
the full excess range, and no connectedness or positive minimum degree is
assumed. The remaining $115$ pairs at order 34 admit particularly short
individual tests.

\newpage
\section{Five tests at order 34}\label{sec:cuts}
Fix an orientation. Let $u_i$ and $v_j$ be the heavy-row and heavy-column
loads, respectively. Write $F$ for the set of $f$ deficient columns, indexed
with their deficiencies $d_j$ and loads $x_j$. Each heavy row uses a set
$T_i\subseteq F$. The following facts constrain these sets.
\begin{equation}\label{eq:subsets}
 \sum_{j\in T_i}d_j\ge 2+u_i,\qquad
 |\{i:j\in T_i\}|=x_j,\qquad |T_i\cap T_{i'}|\le1\quad(i\ne i').
\end{equation}
The inequality on the left drops $5a_i+s_i+\mu_i$ from \eqref{eq:row}.
The other two assertions express load and rectangle-freeness.

\begin{lemma}\label{lem:cut}
Every realizable signature pair satisfies tests H, B, U, I and C below
in both orientations.
\end{lemma}
\begin{proof}
For H, the $t$ largest heavy-row loads have sum at most
$\sum_{j=1}^k\min(t,v_j)$ for every $1\le t\le h$, by counting the
contribution of each heavy column. For B, balance the sizes of the $T_i$.
Each column pair occurs at most once, so
\[
 B\left(\sum_{j\in F}x_j,h\right)\le\sum_i\binom{|T_i|}2\le\binom f2.
\]
For the last three tests choose any $J\subseteq F$. Set $t=|J|$ and
$A=\sum_{j\in J}x_j$. For a possible set $T$ put $r=|T\cap J|$ and
$s=|T\setminus J|$. With $g$ and $U$ given in Table~2, require
\begin{equation}\label{eq:cut}
 \sum_{i=1}^{h}\min_{\substack{T\subseteq F\\ \sum_{j\in T}d_j\ge 2+u_i}}
          g(r,s)\ \le\ U .
\end{equation}
An empty minimum is infinite. The actual sets would contribute at least
the sum of minima. Their $r$ terms sum to $A$. Each extra term counts
pairs of a specified kind, with no pair charged to two rows.
\end{proof}

\begin{center}
\begin{tabular}{@{}clll@{}}\toprule
Test & $g(r,s)$ & Capacity $U$ & Pairs charged\\\midrule
U & $r$ & $A$ & None\\
I & $r+\binom s2$ & $A+\binom{f-t}2$ & Both outside $J$\\
C & $r+rs$ & $A+t(f-t)$ & One in $J$, one outside\\\bottomrule
\end{tabular}
\end{center}
\smallcap{Table 2}{Row scores and their collective upper bounds.}

\head{Example}
For pair 99 in the zero-based list, $u=(0,0,0,1,1,1)$ and the
$(d_j,x_j)$ are $(1,3),(2,3),(2,3)$. Take $J$ to consist of the last
two columns. Under C a demand of two costs at least one. A demand of
three uses both columns of $J$ or a crossing pair, costing at least two.
The minimum sum is $9$, exceeding $6+2=8$.

\head{Finite check}
Try H, B, U, I, C in this order before transposing and repeating. Try
all $J$ in each of the last three tests. At most four deficient columns
occur here, hence at most 16 subsets per row. The first failed tests
exclude $9,46,27,19,11$ pairs respectively, including 15 exclusions on
transposition. IDs $0,7,113$ survive. No sufficiency assertion is needed.

\newpage
\section{Four local obstructions}\label{sec:local}
In all five remaining pairs $h=k$, $a=b=0$, the row and column signatures
agree, and $W=\rho$ in both orientations. Lemma~\ref{lem:miss} implies that
each heavy vertex meets every other vertex on its side. Each receives
exactly $p$ plus its load in deficiency.
\begin{center}
\begin{tabular}{@{}ccc lll@{}}\toprule
$n$ & $h$ & $e$ & Heavy & Ordinary & Deficient\\\midrule
\profilerows\bottomrule
\end{tabular}
\end{center}
\smallcap{Table 3}{Heavy and ordinary entries are loads. Deficient entries are
$(\deg,x)$. Superscripts give multiplicities.}

\subsection{Order 35}
\head{Six heavy rows}
Each degree-five row touches three heavy columns of load zero. Its two
other neighbours must therefore cover the six heavy rows. Only the
two deficient columns have load three, and none has larger load.
Both deficient rows must use both deficient columns, giving a rectangle.

\head{Nine heavy rows}
Each deficient row meets all nine heavy rows through three heavy and
two light neighbours. Their loads are bounded by one and three, respectively.
Equality forces all three heavy neighbours to have load one.
The five deficient rows need 15 incidences with the six heavy columns
of load one. Each such column touches one heavy row and six light rows.
If $r$ of the latter are deficient, it meets
$6+5(6-r)+4r=36-r$ other columns. This equals $34$, so $r=2$.
The six columns supply only 12 incidences. This proves the order-$35$
upper bound.

\subsection{Order 34}
\head{Five heavy rows}
Label the deficient columns $A,B,C,D$ in order of loads $3,3,2,2$.
Every heavy row needs two of these columns. There are ten incidences,
so each uses two. The five pairs are distinct. The missing pair must
be $CD$, by the loads. A deficient row of load three has three heavy
neighbours of load zero. Its two remaining neighbours must cover exactly
five heavy rows, so their loads are three and two. If the first is $A$,
the two rows outside it are $BC$ and $BD$. They already meet in $B$,
which has load three. No column of load two can contain both. Exchanging
$A$ and $B$ excludes the other choice.

\head{Six heavy rows}
Let $Z$ be the column of degree four, and $T_1,T_2,T_3$ the columns
of degree five. The three heavy rows outside $Z$ each use at least two
$T$ columns. No pair can recur, so these rows use exactly the three
different pairs. They receive just two units of deficiency and have load
zero. The three heavy rows on $Z$ thus each have load one.

The row of degree four needs three heavy neighbours of load one and a light
neighbour of load three to meet all six heavy rows. Its three heavy neighbours
already account for the heavy rows on $Z$. Its light neighbour must contain
all three heavy rows outside $Z$. Every pair of those rows already meets in
a $T$ column, yet no $T$ contains all three. This is impossible.

\newpage
\section{The residual block at order 34}\label{sec:structure}
Only the last line of Table~3 remains. There are three heavy vertices on
each side. Write $Z_r,Z_c$ for the unique row and column of degree four.
Each touches all three opposite heavy vertices. The heavy columns have
load zero, so the fourth neighbour of $Z_r$ must contain all three heavy
rows. Only $Z_c$ does. This proves $Z_r\sim Z_c$ and exhausts their degrees.

\subsection{Marked and unmarked vertices}
An ordinary vertex is \emph{marked} if it has a heavy neighbour and
\emph{unmarked} otherwise. The three heavy rows already meet at $Z_c$,
so their other neighbours give three disjoint classes of six marked
columns. The same argument gives three classes of marked rows. Each
side has 18 marked and 12 unmarked vertices.

Every ordinary row meets each heavy row once. It cannot use $Z_c$,
so it must use exactly one marked column from each of the three classes.
A marked row uses one heavy column as well. Hence it has two unmarked
neighbours, whereas an unmarked row has three. The transposed conclusions
hold for columns. In marked-first order the ordinary block is
\begin{equation}\label{eq:block}
    M_{\rm ord}=\begin{pmatrix}X & B_0\\ C_0 & D_0\end{pmatrix},
    \qquad X\in\{0,1\}^{18\times18},\quad D_0\in\{0,1\}^{12\times12}.
\end{equation}
Every row and column of $X$ and of $D_0$ sums to three. Rows of $B_0$
are distinct two-element sets, by rectangle-freeness. They form the 18
edges of a simple cubic graph $G$ on the unmarked columns. Similarly the
columns of $C_0$ form the edges of a simple cubic graph $H$ on the unmarked
rows. These identifications are bijections.

\subsection{Two graphs of missed pairs}
Each unmarked row meets $6\cdot3=18$ marked rows, all distinct.
It meets three other unmarked rows via marked columns and six via
unmarked columns. Thus it misses exactly two of the other eleven
unmarked rows. It also misses $Z_r$, and it meets all three heavy rows.
The same holds on the column side. Let $S,R$ be the adjacency matrices of
the simple $2$-regular graphs of missed unmarked row and column pairs.

\begin{lemma}\label{lem:intertwine}
The unmarked block satisfies
\begin{equation}\label{eq:intertwine}
                         S D_0=D_0 R .
\end{equation}
\end{lemma}
\begin{proof}
Take the unmarked row and column block of
$(MM^{\tpose})M=M(M^{\tpose}M)$ for the full matrix $M$.
The relevant rows of $MM^{\tpose}$ have diagonal six, ones at all
meetings and zeros at the three misses. The all-one contribution to the
product is six at every entry, and the diagonal correction gives $5D_0$.
The $Z_r$ correction vanishes because $Z_r$ has no unmarked neighbour.
The remaining correction is $-SD_0$. On the right the corresponding terms
are the same except for $-D_0R$ in place of $-SD_0$.
\end{proof}

\newpage
\section{Generating all cycle systems}\label{sec:cycles}
A simple $2$-regular graph is a disjoint union of cycles of length at least
three. The nine partitions of 12 into such parts are listed in Table~4.
For each partition, label the vertices of $R$ consecutively around its cycles,
moving the columns of $D_0$ with them. Row labels remain free.

Let $\mathcal T_R$ be the triples of $\{0,\ldots,11\}$ containing no edge of
$R$. Every row of $D_0$ is such a triple, and any two rows share at most one
point. On a cycle of $S$, view the successive rows as column indicators $d_i$.
By \eqref{eq:intertwine} they satisfy
\begin{equation}\label{eq:rec}
                 d_{i+1}=R d_i-d_{i-1}.
\end{equation}

\begin{lemma}\label{lem:coverage}
The following enumeration covers every possible $(S,D_0)$ up to row
relabelling for the fixed labelled graph $R$.
\end{lemma}
\begin{proof}
Start with every ordered pair $d_0,d_1$ of triples of $\mathcal T_R$
sharing at most one point. Equation~\eqref{eq:rec} leaves at most one next
row. Use signed integer subtraction. Except on return to $d_0$, require a
binary indicator in $\mathcal T_R$ and reject any repeated column pair.
For a return after $l$ rows require
\[
  3\le l\le12,\qquad d_l=d_0,\qquad R d_0-d_{l-1}=d_1 .
\]
Check the equation cyclically at all positions. A true cycle obeys every
test and its first row cannot recur before closure.

All triples on a cycle are distinct. Give triple $T$ the mask
$\sum_{j\in T}2^j$. Rotate to the unique smallest mask and choose the
direction in which the second mask is smaller than the last. Reversal
preserves \eqref{eq:rec}. Choose subsets of the resulting cycles with
total length 12, using no column pair twice and each point exactly three
times. Identical cycles cannot occur twice because they would reuse a pair.
Ordering the chosen cycles by their list indices only permutes rows.
Thus the cycles of any true $S$ yield one of the enumerated systems.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Type of $R$ & Directed & Cycles & Cores & Local & Complete $X$\\\midrule
\censusrows\bottomrule
\end{tabular}
\end{center}
\smallcap{Table 4}{Directed cycles retain a start and a direction. A core
is a selected system. Local counts cores having a matching for every row.
The last column counts blocks, possibly several from one core.}

Expanding the 300 retained cycles by rotations and reversals recovers
exactly the 2562 directed sequences without duplication. The counts use the
specified labels. They need not count isomorphism classes.

\newpage
\section{Extending a core by perfect matchings}\label{sec:matching}
For two unmarked columns there are three possibilities. They miss, meet
in an unmarked row, or meet in a marked row. Consequently $G$ consists
of the pairs outside $R$ that occur in no triple of $D_0$. Recover $H$
by transposing, using $S$. In each core, sort the triples lexicographically,
moving $S$ with them, and index the edges of $G,H$ in lexicographic order
from 0 to 17. Write $G_i,H_j$ for their endpoint sets.

\begin{lemma}\label{lem:match}
For a marked row indexed by $G_i$ put
\[
 U_i=\{r:\operatorname{supp}(D_0[r,*])\cap G_i=\varnothing\}.
\]
The three marked columns of row $i$ have indices $X_i$ such that the
edges $H_j$, $j\in X_i$, form a perfect matching on the six vertices of $U_i$.
Moreover,
\begin{equation}\label{eq:compat}
          |G_i\cap G_k|+|X_i\cap X_k|\le1 \qquad(i\ne k).
\end{equation}
\end{lemma}
\begin{proof}
The two columns indexed by $G_i$ have disjoint supports in $D_0$ since
they already meet in row $i$. Together they meet six unmarked rows.
Every remaining unmarked row must meet row $i$ exactly once, by
Section~\ref{sec:structure}. It cannot do so through a heavy column.
The three marked neighbours of $i$ must therefore cover precisely those
six remaining rows once each. The left side of \eqref{eq:compat} counts
meetings of two marked rows in ordinary columns.
\end{proof}

\subsection{Joint choices}
For each $i$, enumerate all three-element subsets of the 18 edge indices
whose endpoints partition $U_i$. Call this list $\mathcal D_i$.
For each pair $i,k$ form the relation of choices in
$\mathcal D_i\times\mathcal D_k$ satisfying \eqref{eq:compat}.
Table~5 gives the first applicable outcome for each core.
\begin{center}
\begin{tabular}{@{}lr@{}}\toprule
Outcome & Cores\\\midrule
Some $\mathcal D_i$ is empty & 4512\\
Some pair relation is empty & 444\\
Some row has no choice with a partner at every other row & 36\\
All domains are singletons & 6\\
All domains have size two & 146\\\midrule
Total & 5144\\\bottomrule
\end{tabular}
\end{center}
\smallcap{Table 5}{The 632 locally matchable cores are the last four rows
above the total. In the third test different choices can fail at different rows.}
For example, to perform the third test on row $i$, project its relation
with each other row onto $\mathcal D_i$ and intersect all 17 projections.
An empty intersection rejects the core even if each of those relations
separately contains an allowed pair.

Each of the first three obstructions precludes any simultaneous choice.
Every domain in the locally matchable cases has size at most two, checked
by enumerating the full list. After those three tests, no case with mixed
domain sizes remains. The six singleton cases give six blocks.

\newpage
\subsection{Two binary choices suffice in the remaining cases}
Number the two matchings at each row by $0,1$ in lexicographic order.
Build a graph on the 18 rows. Join two rows when their entire allowed
relation is $\{(0,0),(1,1)\}$ or $\{(0,1),(1,0)\}$. Label the edge by
$\epsilon=0$ in the first case and $\epsilon=1$ in the second. The choice
bits then obey $b_i+b_k=\epsilon\pmod 2$ on that edge.

In each of the 146 binary cases, propagation from a root in each component
yields consistent offsets, and the graph has exactly two components.
Both facts are checked. Thus all choices satisfying these edge equations
are obtained by trying both root bits independently. For each of the
$146\cdot4=584$ trials, test \emph{every} pair relation, including those
not used as edges. Exactly 258 trials pass. Each of the $6+258=264$
resulting blocks uses each $H$ edge three times. The program signals an
error on any unexpected domain pattern, component count or multiplicity.

\section{A four-clique obstruction}\label{sec:clique}
For each block join $i,k$ if $G_i\cap G_k\ne\varnothing$ or
$X_i\cap X_k\ne\varnothing$. Adjacent vertices cannot belong to the same
heavy class since they would then meet at both an ordinary column and a
heavy column. The three heavy columns would give a proper three-colouring.

\begin{proposition}\label{prop:clique}
Each of the 264 conflict graphs contains a copy of $K_4$.
\end{proposition}
\begin{proof}[Finite verification]
For each block, take every four-element subset of $\{0,\ldots,17\}$
and test the six pairs by the preceding rule. Six graphs have 27 such
cliques each, and the other 258 have 36 each. The file \texttt{grids.jsonl}
specifies one witnessing quadruple per graph. Figure~2 gives the first.
\end{proof}

\begin{center}
\begin{minipage}{.39\linewidth}\centering
\setlength{\unitlength}{1pt}
\begin{picture}(142,109)(-15,-11)
\thicklines
\color{deep}\put(0,0){\line(2,3){56}}\put(0,0){\line(1,0){112}}\put(112,0){\line(-2,1){56}}
\color{rust}\put(56,84){\line(2,-3){56}}\put(56,84){\line(0,-1){56}}\put(0,0){\line(2,1){56}}
\color{ink}
\put(0,0){\circle*{5}}\put(56,84){\circle*{5}}\put(112,0){\circle*{5}}\put(56,28){\circle*{5}}
\put(-6,0){\makebox(0,0)[r]{$0$}}\put(56,93){\makebox(0,0){$1$}}
\put(118,0){\makebox(0,0)[l]{$9$}}\put(56,17){\makebox(0,0){$10$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}{.59\linewidth}\centering
\begin{tabular}{@{}rcc@{}}\toprule
$i$ & $G_i$ & $X_i$\\\midrule
\cliquetable\bottomrule
\end{tabular}
\end{minipage}
\end{center}
\smallcap{Figure 2}{Type $3+9$, core 2, block 0. Pairs $(0,1),(0,9),(9,10)$
share $G$ endpoints $0,5,3$ respectively. Pairs $(0,10),(1,9),(1,10)$
share $H$ indices $13,14,11$ respectively.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
A four-clique requires four colours. This contradicts the heavy classes
and excludes the last order-$34$ profile. Section~\ref{sec:local} excludes
all others at both orders. Figure~1 and Appendix~\ref{app:support} give equality.
\end{proof}

\newpage
\section{Symmetric maximizers}\label{sec:sym}
Let $z_{\rm sym}(n)$ be the same maximum subject to $M=M^{\tpose}$,
with unrestricted diagonal. Alekseyev conjectured that $z_{\rm sym}(n)=z(n)$
for all $n$ \cite{oeis}.
\begin{corollary}
The conjecture holds for $n=34,35$. In each case there are at least two
symmetric maximizers inequivalent under simultaneous row and column
relabelling.
\end{corollary}
\begin{proof}
Let $A$ be a witness in Appendix~\ref{app:support}. For each permutation
$\pi$ in that appendix, set $M_{ij}=A_{i,\pi(j)}$.
Testing $\pi(j)\in\operatorname{supp}(A_{i,*})$ against
$\pi(i)\in\operatorname{supp}(A_{j,*})$ gives equality of the two indicators
for every $i<j$. These permutations preserve weight and rectangle-freeness.
Counting $i$ with $\pi(i)\in\operatorname{supp}(A_{i,*})$ gives traces
$0,8$ at order 34 and $1,9$ at order 35. Apply Theorem~\ref{th:main}
and invariance of trace under simultaneous relabelling.
\end{proof}
This argument makes no assertion about symmetrizability of an arbitrary
maximizer or about the list of all possible traces.

\section{Reproducing the finite checks}\label{sec:checks}
All calculations use Python 3.10 or later and its standard library.
In the source distribution with \texttt{anc/}, the following commands read the
matrices and permutations from the article, reproduce the data identifier
and check the resulting files. Use a new directory name for \texttt{results}.
\begin{quote}\small
\texttt{python -I -B anc/review.py -{}-tex evidence.tex -{}-out results}\\
\texttt{python -I -B anc/check.py -{}-data results}
\end{quote}
In the companion repository \texttt{zarankiewicz-34-35}, run
\begin{quote}\small
\texttt{python -I -B reproduce.py}\\
\texttt{python -I -B reproduce.py -{}-full}
\end{quote}
The first repository command regenerates six data files, checks the
inequalities and four-cliques, and compares data with the typeset tables.
The second adds the checks described below. The enumeration uses no solver
or random seed.

\head{Data conventions}
Matrices and permutations in the appendix use one-based indices. The
finite search uses zero-based indices. Within a type of $R$, admissible
triples are indexed lexicographically. A core is ranked by its sorted list
of twelve triple indices. The computation checks that no two retained
systems have the same list for a fixed $R$ and stops if this fails.
Blocks are sorted lexicographically within each core.

\head{Scope of the checks}
The direct enumeration implements Sections~\ref{sec:sieve}--\ref{sec:clique}.
The separate checker tests each numerical rejection in \texttt{step4.tsv}
and the six stated conflict edges in each record of \texttt{grids.jsonl}.
Those tests certify individual records. Exhaustiveness also uses the
enumeration and the implications proved above. In particular, the argument
requires only that every counterexample reaches a candidate, even if many
candidates cannot be realized by a matrix.

\head{Checking one record by hand}
In a grid record, the lists $G,H$ refer to disjoint sets of twelve
vertices. Each entry of $X_i$ indexes an edge of $H$.
To check a matching, cross out every triple meeting
$G_i$ and read the surviving row indices. Compare them with the six
endpoints of the three indicated $H$ edges. For the clique test one may
instead form the five-element sets
$G_i\cup\{12+j:j\in X_i\}$. Two such sets intersect exactly when their
vertices are adjacent in the conflict graph.

\newpage
\subsection{Cross-checks and proof status}
A second computation assigns subsets of heavy rows to deficient columns,
charging each selected row the column's deficiency and forbidding repeated
row pairs. It gives the same three surviving pairs at order 34.
A separate implementation of the cycle search packs indicator sums in
base four, enumerates matchings by backtracking and tests three-colourability
directly. The 5144 triple systems and the multiplicities of the blocks
agree. The two profile implementations share some code for the early
counting tests.

The optional SAT archive contains 14 Boolean instances. One collects
the rejected signature pairs, four encode the local contradictions and
nine cover the cycle types. In each cycle formula, selecting all twelve
triples of a listed core activates its block constraints. An unlisted
selection of twelve triples satisfying the selector clauses would allow
every gate to be false. A refutation therefore also tests completeness
relative to those clauses. As a control, deleting each activation clause
in turn admits a satisfying assignment for the omitted core.

A separate generator reconstructs the 14 formulas byte for byte. The
LRAT traces use only reverse unit propagation \cite{lrat}.
For each added clause the checker assumes the negations of its literals,
follows the indicated unit clauses to a contradiction, and requires
the final clause to be empty. Across the 14 formulas it checks
$1\,178\,006$ input clauses, $71\,900$ additions and $3\,541\,020$
propagation hints.

These traces establish unsatisfiability of the encoded formulas.
The proof in this paper uses the direct enumeration independently of the
SAT encoding. The accompanying Lean files address individual lemmas,
lower witnesses and a conditional replay theorem. Neither upper bound
has an end-to-end Lean proof in this package.

\subsection*{Research provenance and use of AI}
Junwei Gan initiated Project Footprint, set the research objective and
requested successive adversarial checks. The mathematical development,
programming and drafting relied extensively on generative AI. The tool
names below follow the project records.

GPT-6.3 Astra proposed the reductions, carried out the initial searches
and drafted the original argument. A separate Astra session produced
a second computational audit, SAT certificates and partial Lean
formalizations. Gemini 4 Neon and Kimi K3.1 Pro provided critiques of the
encoding, formalization gaps and mathematical exposition. OpenAI Codex
recomputed the finite cases, reconstructed the formulas, developed the
individual inequality tests, the binary matching check and the four-clique
certificates, and prepared this integrated manuscript and its repository.

These checks were internal to the project. No external human referee report
or independent certification of the full proof is claimed. The lower
constructions are credited to \texttt{pinetail-a}.

\head{Data identifier}
The following SHA-256 identifies the manifest of the six enumeration
files in \texttt{verify/data/}. The manifest convention is specified in
\texttt{tools/evidence\_tex.py}.
\begin{center}\small\ttfamily\datadigest\end{center}

\newpage
\appendix
\linespread{1.0}\selectfont
\section{Explicit witnesses and column permutations}\label{app:support}
Each entry below lists the old column indices of the ones in the indicated
row, in increasing order. The two matrices appear in \cite{lower}.
Counting all pairs within each row and checking that none repeats verifies
the lower bounds without an external file.
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{.98}
\begin{tabular}{@{}rll@{}}\toprule
Row & Order 34, weight 204 & Order 35, weight 213\\\midrule
\supportrows\bottomrule
\end{tabular}
\endgroup
\end{center}
\smallcap{Table 6}{Column permutations. Read both lines of each entry
consecutively. The $j$th number is the old column used in position $j$.}
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.01}
\begin{tabular}{@{}rrl@{}}\toprule
$n$ & $\tr M$ & $\pi(1),\ldots,\pi(n)$\\\midrule
\permutationrows\bottomrule
\end{tabular}
\endgroup
\end{center}

\newpage
\linespread{1.08}\selectfont
\section{Verification guide for the two enumerations}\label{app:alg}
The following procedures specify a compact implementation independent of
the order in which the search visits its branches. They can be used to check
the counts without reading a list of preselected cores.

\head{Signature checks}
For each pair from Step 3 at order 34, test H for all prefixes in decreasing
load order, then B. For each remaining rule in Table~2 and each $J\subseteq F$,
tabulate the minimum in \eqref{eq:cut} by trying all subsets $T$ of $F$.
Add the minima with the multiplicities of the row loads. Reject the pair
as soon as a capacity is exceeded. If none is exceeded, transpose and repeat.
At order 35 skip this step. In both cases check the entire surviving
signatures against Table~3.

\head{Core and block checks}
The following slower alternative to the two-bit procedure uses only
the pair test and the required column multiplicities.
\begingroup\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\quad\=\quad\=\kill
\textbf{for} each partition of 12 into parts at least three\\
\> form $R$ and enumerate triple cycles by Lemma~\ref{lem:coverage}\\
\> \textbf{for} each subset of cycles with total length 12 and no repeated column pair\\
\>\> require three uses of every point, then construct $S,D_0,G,H$\\
\>\> compute every $\mathcal D_i$ by Lemma~\ref{lem:match}\\
\>\> \textbf{if} some $\mathcal D_i$ is empty, continue to the next core\\
\>\> branch over the choices $X_i\in\mathcal D_i$ in order of increasing domain size\\
\>\>\> cut a branch if \eqref{eq:compat} fails or some $H$ index has been used four times\\
\>\>\> on each complete branch, test the conflict graph for a four-clique
\end{tabbing}
\endgroup
There are $18\cdot3$ selections distributed among 18 indices, so an upper
capacity of three forces equality everywhere. The pair and capacity
violations persist under extension.

\smallcap{Witness file hashes}{SHA-256 of the ASCII support lists, with
one space between entries and an LF after every row.}
{\small\ttfamily
34\quad\hashFour\\
35\quad\hashFive\par}

\end{document}